\documentclass[11pt,a4paper]{article}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{22,63,101}
\usepackage[colorlinks=true,allcolors=inkblue]{hyperref}
\hypersetup{pdftitle={Approximate equilibria in multiplayer stopping games},
 pdfsubject={Discrete time and arbitrary public filtrations},pdfauthor={Dimitris Moustakas}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathcal F}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\pass}{\mathrm{pass}}
\newcommand{\Z}{\mathcal Z}
\numberwithin{equation}{section}
\begin{document}

\begin{center}
  {\LARGE\bfseries Approximate equilibria in\\[.12em] multiplayer stopping games\par}
  \vspace{.7em}
  {\large Dimitris Moustakas\par}
  \vspace{.35em}
  {\small 12 December 2026\par}
\end{center}

\begin{abstract}
We prove existence of $\eps$-Nash equilibria for every $\eps>0$ in
discrete-time stopping games with finitely many players and an
arbitrary public filtration. We assume uniform integrability of the
payoffs at bounded stopping times and an integrable payoff if no one
stops. After a fixed finite date the equilibrium prescribes waiting
forever, although a deviator may stop at any date. We choose countably
many forecasts of the entire sequence of payoff tables. Conditional
on all of them failing, the filtration satisfies the atomlessness
hypothesis of Simon, Solan and Tomkowicz. Where a forecast succeeds,
we use equilibria for deterministic sequences of tables. For
deterministic sequences, we extend the Brouwer degree argument for
quitting games by treating a finite interval of dates as a single game.
\end{abstract}

\section{Introduction and result}\label{sec:main}

In a discrete-time stopping game the players choose randomized
stopping times with respect to a common filtration. If the first
stop occurs at date $t$, the players receive the payoff vector
specified in the table at $t$ for the set of players who stop then.

Shmaya and Solan \cite{ss} proved the existence of $\eps$-Nash
equilibria for two players. Simon, Solan and Tomkowicz
\cite[Theorems~2.11 and~2.12]{sst} proved existence for three players
under any public filtration and for any finite number of players under
a conditionally atomless filtration.

We settle the case they left open, that of four or more players
under an arbitrary filtration. In Section~\ref{sec:reduce} we
deduce the general result from their Theorem~2.11 and the case of
a trivial filtration.

When the filtration is trivial, the players know the entire sequence
of payoff tables in advance. A constant sequence gives a quitting
game \cite{quitting}. Even two alternating tables pose a difficulty.
Let the table be $A$ on even dates and $B$ on odd dates. Suppose
the players use an $\eps$-equilibrium of the quitting game with
table $A$ on the even dates and wait on the odd ones. Whenever play
reaches an odd date, any player can stop there alone. Her payoff
for doing so is given by $B$, on which the equilibrium inequalities
for $A$ impose no restriction.

\subsection{The game}

Let $I=\{1,\ldots,n\}$ with $2\le n<\infty$, and let $(\F_t)_{t\ge0}$
be a filtration on $(\Omega,\F,\Prob)$ in discrete time. Write
$\F_\infty=\sigma(\bigcup_t\F_t)$. The table
$X_t=(X_{S,t})_{\varnothing\ne S\subseteq I}$ is $\F_t$-measurable,
with $X_{S,t}\in\R^n$. At date $t$ all players have information $\F_t$.
A strategy for player $i$ is an adapted process $(p_{i,t})_{t\ge0}$
of stopping probabilities. If play reaches $t$, player $i$ stops
when a fresh uniform draw on $[0,1]$ is below $p_{i,t}$. We take
these private draws on an independent product space and use $\Prob$
also for the joint law.

If the first stop occurs at $t$ and the players stopping then form
$S$, the payoff vector is $X_{S,t}$. If nobody ever stops the payoff
is an integrable $\F_\infty$-measurable vector $\chi$, which may be
zero. Write $u(p)$ for the expected payoff vector. An
$\eps$-Nash equilibrium is a profile $p$ with
\[
  \operatorname{Reg}(p):=\max_{i\in I}\sup_{q_i}
    \bigl(u_i(q_i,p_{-i})-u_i(p)\bigr)\le\eps ,
\]
where $q_i$ ranges over all strategies of player $i$.

Put $V_t=\max_{S\ne\varnothing}\norm{X_{S,t}}$. We assume that
$(V_t)$ is of class~$(D)$, meaning that the family of $V_T$ over
bounded stopping times $T$ of the public filtration is uniformly
integrable. Equivalently,
\begin{equation}\label{eq:D}
   \lim_{M\to\infty}\ \sup_{T\ \mathrm{bounded}}\E[(V_T-M)_+]=0 .
\end{equation}

\begin{theorem}\label{thm:main}
Under \eqref{eq:D}, for every $\eps>0$ there exist an
$\eps$-Nash equilibrium $p$ and a deterministic date $H<\infty$
such that $p_{i,t}=0$ for all $i$ and $t>H$.
Deviations remain unrestricted.
\end{theorem}

The same profile works for every horizon $N\ge H$ if play through $N$
without a stop pays $\E[\chi\mid\F_N]$. Indeed, a deviation in that game
extends to the infinite game by waiting forever after $N$. The expected
payoff is unchanged, as the event of survival through $N$ depends only
on $\F_N$ and the private draws through $N$.

The usual hypothesis $\E[\sup_t V_t]<\infty$ implies \eqref{eq:D}
by domination. To see that the converse fails, let
$Z_t=2^t\one_{\{\text{the first }t\text{ fair coin tosses are heads}\}}$
under the natural filtration of independent tosses, and take
$V_t=Z_t/(t+1)$. For every bounded stopping time $T$, $\E[Z_T]=1$
by the martingale property. For $M\ge 2^k$ the contribution to
$\E[(V_T-M)_+]$ comes only from $T>k$ and is at most $1/(k+2)$.
Yet on the event that the first tail occurs on toss $k+1$, the
supremum is at least $2^k/(k+1)$. Summing over $k$ gives infinite
expectation.

\subsection{The deterministic problem}

Suppose the sequence of tables is deterministic and the players
receive no public signals. Write $r_{S,t}$ for the payoff vector
when the first stop occurs at $t$ and the players stopping then
form $S$. Write $x\in\R^n$ for the payoff if everyone waits forever.

At each date there is only one history at which the game is still
in progress. Player $i$ can therefore sample in advance the first
date $T_i$ at which her strategy prescribes stopping along this
history, with $T_i=\infty$ if she never stops. Conversely, a law of
$T_i$ can be played by stopping at each date $t$ with probability
$\Prob(T_i=t\mid T_i\ge t)$ whenever the conditioning event has
positive probability. The players sample their dates independently.
By linearity in the deviating player's law, pure dates suffice to
compute the supremum of her payoffs. A profile has a \emph{common
deadline} if some finite $H$ satisfies $\Prob(T_i\le H)=1$ for every $i$.

\begin{proposition}\label{prop:det}
For every bounded deterministic sequence of payoff tables, every
$x\in\R^n$ and every $\eps>0$, there exists an $\eps$-Nash equilibrium
in independent date laws. If distinct players $i,j$ satisfy
\begin{equation}\label{eq:cross}
    \liminf_{t\to\infty} r_{\{j\},t}^i
       \le \limsup_{t\to\infty} r_{\{i\},t}^i ,
\end{equation}
then for every $\eps>0$ there is a profile with a common deadline
that is an $\eps$-Nash equilibrium simultaneously for all $x\in\R^n$.
\end{proposition}

In Theorem~\ref{thm:main} each player's stopping date belongs to
$\{0,\ldots,H\}\cup\{\infty\}$. A common deadline in
Proposition~\ref{prop:det} excludes $\infty$ from every prescribed
law. Every unilateral deviator then faces an opponent who will stop
by $H$ if play continues that long. This explains why the same
profile can work for all $x$.

\subsection{Proof strategy}

A single observation can refute a forecast of the entire sequence
of tables, yet no finite number of observations need confirm it.
In Section~\ref{sec:reduce} we choose a countable list of forecasts.
Conditional on all of them failing, every forecast has probability
zero of success. This gives the conditional atomlessness needed for
\cite[Theorem~2.11]{sst}. Where a forecast succeeds we apply
Proposition~\ref{prop:det} to the path it predicts. At a sufficiently
late finite date the players can identify the first correct forecast,
or the absence of one, with arbitrarily small probability of error.

For a constant table the deterministic game is a quitting game.
The proof in \cite{quitting} studies the equilibria of a single date
as the payoff for continuing varies. With several recurring tables,
a player waiting for one to reappear may prefer to stop at an
intervening date. We retain every date in a finite interval as a
separate action. A player may also pass. If all pass, they receive
$w$. Write $H_P(w)$ for the payoff under a profile $P$ on the interval.

Suppose \eqref{eq:cross} holds and regret among profiles with a common
deadline is bounded away from zero. For each date $u$ we assign a
payoff $w$ to reaching $u$ and minimize a weighted difference between
regret and the probability of stopping before $u$. Write $F_u(w)$ for
the minimum. In Section~\ref{sec:det} we obtain $F_u(H_P(w))>F_v(w)$
for equilibria $P$ on $[u,v)$ with positive probability of stopping
and continuation payoffs in a suitable set.

We need the \emph{same} function on both sides. Choosing endpoints
at which the functions are uniformly close leaves an error that may
exceed the entire increase when stopping is unlikely. After rounding,
we can choose intervals containing every recurring table. In
Section~\ref{sec:interval} we consider equilibria on these intervals
as the probability of stopping tends to zero. Conditional on a stop,
the probability that two or more players chose finite dates tends to
zero as well. On all sufficiently late intervals, each date a player
uses maximizes her payoff from stopping alone. We prove that the
function increases towards each such solo payoff.

We can now fix one interval and follow the components of the
superlevel sets of a single function. For a continuation payoff in
one component, we count by Brouwer degree the equilibria whose payoffs
lie in that component. When $d$ components merge, the contributions
from equilibria with positive probability of stopping simply add.
If everyone strictly prefers to pass against opponents who pass,
the equilibrium in which everyone passes is counted $d$ times before
the merger and once afterwards. In Section~\ref{sec:degree} this
gives a bound on the degree of each component that contradicts the
total degree of one.

\section{From deterministic paths to arbitrary filtrations}\label{sec:reduce}

\subsection{Reduction to finitely many tables}\label{sec:finite}

Clip all entries of the tables and of $\chi$ to $[-M,M]$. Fix a
profile and the private draws. The first stop $\theta$ is then a
public stopping time, possibly infinite. On $\{\theta<\infty\}$
the clipping error is at most $(V_\theta-M)_+$. Apply Fatou's
lemma to $(V_{\theta\wedge k}-M)_+$ and integrate over the draws.
Including the event of perpetual continuation, the expected error
is bounded by
\[
 \sup_{T\ \mathrm{bounded}}\E[(V_T-M)_+]
        +\E[(\norm{\chi}-M)_+]\ \longrightarrow\ 0
         \qquad\text{by \eqref{eq:D}.}
\]
This also proves integrability of the payoff under every profile.
Any uniform payoff error costs at most twice that amount in regret.

For the bounded game subtract $\E[\chi\mid\F_t]$ from every entry at
$t$ and replace $\chi$ by zero, as in \cite[Remark~2.5]{sst}. This
subtracts $\E[\chi]$ from every expected payoff, since with the
draws fixed $\{\theta=t\}\in\F_t$. Rounding the resulting tables
to a finite grid costs at most the mesh in payoffs. We may thus
assume finitely many tables, a common bound $M$ and payoff zero
at infinity.

It now suffices to find arbitrarily small regret. For any fixed
profile, let $\theta_i$ be the first date player $i$ would stop along
continued play, allowing $\infty$. Set all prescribed stopping
probabilities after $H$ to zero. Coupling the private draws, the
change in prescribed payoffs and in payoffs against any fixed
deviation is bounded in expectation by
\[
     2M\sum_i\Prob(H<\theta_i<\infty)\ \longrightarrow\ 0 .
\]
For a deviation only the opponents' dates need be included in this
sum. Thus the finite bound on prescribed stopping opportunities in
Theorem~\ref{thm:main} follows as well.

\subsection{Forecasts of the entire path}

A filtration is conditionally atomless if for each $t$ and
$B\in\F_\infty$ there is $B'\in\F_\infty$ with $B'\subseteq B$ and
\[
  0<\Prob(B'\mid\F_t)<\Prob(B\mid\F_t)
  \quad\text{almost surely on }\{\Prob(B\mid\F_t)>0\}.
\]
It suffices below to construct a conditional half of each $B$.

Encode the infinite sequence of tables by an $\F_\infty$-measurable
real $Y\in[0,1]$. For example, represent the $m$ tables by the digits
$0,\ldots,m-1$ in base $m+1$. The space of all sequences then has
compact image and the inverse on that image is continuous. A
\emph{forecast} is a $[0,1]$-valued random variable $Z$ measurable
with respect to $\F_t$ for some finite deterministic $t$. It
succeeds on the event $\{Y=Z\}$.

\begin{lemma}\label{lem:split}
There are forecasts $Z_1,Z_2,\ldots$ such that, on writing
\[
  A=\bigcup_{j\ge1}\{Y=Z_j\},\qquad C=\Omega\setminus A,
\]
the filtration under $\Prob_C=\Prob(\,\cdot\mid C)$ is conditionally
atomless whenever $\Prob(C)>0$.
\end{lemma}

\begin{proof}
Let $a$ be the supremum of the probabilities of countable unions of
success events. For each $k\ge1$ choose such a union of probability at
least $a-1/k$. Pooling their forecasts gives a countable family with
union $A$ of probability $a$. For this $A$, every
forecast $Z$ satisfies
\begin{equation}\label{eq:noatom}
              \Prob(C\cap\{Y=Z\})=0,
\end{equation}
since otherwise adding $Z$ would increase the probability.

Suppose $\Prob(C)>0$. Fix $t$ and $B\in\F_\infty$. Work under
$\Prob_C$ on the original measurable space, so all $\F_t$-measurable
versions are defined on $\Omega$. Put $h=\E_C[\one_B\mid\F_t]$.
For rational $q\in[0,1]$
choose versions of $h_q=\E_C[\one_B\one_{\{Y\le q\}}\mid\F_t]$
simultaneously nondecreasing in $q$, with $h_1=h$. The forecast
\[
        Z=\inf\{q\in\mathbb Q\cap[0,1]\colon h_q\ge h/2\}
\]
satisfies
\[
 \E_C[\one_B\one_{\{Y< Z\}}\mid\F_t]\ \le\ h/2\ \le\
 \E_C[\one_B\one_{\{Y\le Z\}}\mid\F_t].
\]
Indeed, approximate $Z$ strictly from below and above by finite-valued
dyadic thresholds, using the empty and full events outside $[0,1]$.
The inequalities at these thresholds follow on their $\F_t$-measurable
level sets and pass to the limit. By \eqref{eq:noatom} equality holds
throughout. Thus $B\cap\{Y\le Z\}$ halves the conditional probability of
$B$ given $\F_t$. This proves conditional atomlessness in the sense of
\cite[Definition~2.7]{sst} for every $t$.
\end{proof}

\subsection{Choosing a forecast at a finite date}

\begin{proof}[Proof of Theorem~\ref{thm:main} given Proposition~\ref{prop:det}]
Let $J$ be the first successful forecast index on $A$, and set $J=0$
on $C$. For any $\alpha>0$ there is a deterministic date $T$ and an
$\F_T$-measurable $\widehat J$ taking values in $\{0,\ldots,m\}$ such that
\begin{equation}\label{eq:guess}
 \Prob(\widehat J\ne J)<\alpha,\qquad
 Z_1,\ldots,Z_m\text{ are }\F_T\text{-measurable}.
\end{equation}
Choose $m$ with $\Prob(J>m)<\alpha/2$ and put
$J_m=J\one_{\{J\le m\}}$. Since $J_m$ is $\F_\infty$-measurable,
martingale convergence gives
\[
   \Prob(J_m=j\mid\F_t)\longrightarrow \one_{\{J_m=j\}}
   \quad\text{almost surely},\qquad j=0,\ldots,m .
\]
At date $T$ let $\widehat J$ be the smallest index maximizing this
conditional probability. For large $T$ the first $m$ forecasts are
observable and $\Prob(\widehat J\ne J_m)<\alpha/2$, giving
\eqref{eq:guess}.

Fix $\eta>0$. On $\{\widehat J=0\}$ play from $T$ onwards an
$\eta$-equilibrium under $\Prob_C$ given by Lemma~\ref{lem:split} and
\cite[Theorem~2.11]{sst}. The shifted filtration has the same
$\F_\infty$, and we use $\Prob_C$ on the original space so that the
strategies are defined on all of $\Omega$. If $\Prob(C)=0$, any
profile will do on $\{\widehat J=0\}$.

On $\{\widehat J=j\}$, $j>0$, decode $Z_j$ and play an
$\eta$-equilibrium of the predicted deterministic game from $T$.
Assign a fixed path to invalid codes. To select the equilibrium as
a Borel function of the path, enumerate the profiles of finitely
supported rational laws on
$\{T,T+1,\ldots\}\cup\{\infty\}$. For each such profile regret is
Borel in the path, being a supremum over countably many pure deviations.
These profiles are dense for the sum of the marginal total variation
distances. For profiles at distance $r$, changing one marginal at a
time shows that each payoff changes by at most $2Mr$, both under
prescribed play and against any fixed pure deviation. By
Proposition~\ref{prop:det} with $\eta/2$ we may therefore take the
first profile with regret at most $\eta$.

Fix an adapted deviation from $T$. For the payoff comparison only,
use the equilibrium under $\Prob_C$ on $C$ and the selected
deterministic equilibrium for the actual path on $A$. On $C$ the
integral of the gain is at most $\eta\Prob(C)$, since the deviation
is admissible under $\Prob_C$. On $A$, fix the public sample point
$\omega$. The deviation induces a date law independent of the
opponents' private draws. Its gain averaged over the private draws
is therefore at most $\eta$.

Whenever $\widehat J=J$, the prescribed profile agrees with the one
used in the comparison. With the deviation fixed, each expected
payoff changes by at most $2M\alpha$ by \eqref{eq:guess}. The tail
thus has regret at most $\eta+4M\alpha$.

Finally, extend the tail to date zero by backward induction, as in
\cite[Lemma~3.1, observation (O2)]{sst}. At each earlier date use a
Nash equilibrium of the simultaneous game with the conditional expected
prescribed continuation payoff if all continue. Such equilibria can be
chosen measurably. For instance, successively bisect the strategy cube,
retaining the first closed subcube meeting the equilibrium set. For
each fixed compact subcube the test is closed in the payoff table by
compactness and the closed Nash graph.

A player who deviates before $T$ may change the probability of
reaching $T$ precisely on the paths where her later deviation is
profitable. Let $d$ denote the gain from the tail part of her
deviation in the game starting at $T$, conditional on $\F_T$.
She can follow the prescription on $\{d\le0\}$ and deviate only
on $\{d>0\}$. The tail bound therefore gives
$\E[d_+]\le\eta+4M\alpha$.

By backward induction, the gain from deviating only before $T$ is
nonpositive. Let $W$ be the conditional probability given $\F_T$ of
reaching $T$ under this deviation. Since the draws from $T$ onwards
are fresh, the additional gain from deviating in the tail is
\[
                \E[Wd]\le\E[d_+]\le\eta+4M\alpha .
\]
Together with Section~\ref{sec:finite}, this proves the theorem.
\end{proof}

\section{Deterministic sequences and finite intervals}\label{sec:det}

We prove Proposition~\ref{prop:det}. Subtract
$\limsup_t r_{\{i\},t}^i$ from every payoff to player $i$, including
$x_i$. Round the finite-date entries to the nearest multiple of a
mesh $h>0$. This gives finitely many tables and changes regret by at
most $h$, uniformly in $x$. We may take $h$ arbitrarily small.

Remove a finite prefix so that every remaining table recurs infinitely
often, and renumber dates from zero. As in Section~\ref{sec:reduce},
a profile for this tail extends by backward induction without increasing
regret. A common deadline is preserved. In that case the prescribed
tail payoff is independent of $x$, so we can use the same prefix for
all $x$.

Keep the notation $r$ for the resulting tables. Before rounding,
player $i$'s centered payoff from stopping alone is eventually below
$h/2$ and lies in $(-h/2,h/2)$ infinitely often. Thus
\[
  \max_t r_{\{i\},t}^i=0,\qquad
  \Z_i:=\{r_{\{i\},t}\colon r_{\{i\},t}^i=0\}\ne\varnothing .
\]
Several tables may give $i$ her best solo payoff while paying the
other players differently. We keep all the corresponding payoff
vectors in $\Z_i$.

Under \eqref{eq:cross}, the centered payoff to $i$ when $j$ stops
alone is below $h/2$ infinitely often before rounding. We will prove
the common deadline assertion whenever the remaining tables satisfy
\begin{equation}\label{eq:rec}
       r_{\{j\},t}^i\le0\qquad\text{for some }i\ne j\text{ and }t .
\end{equation}

If \eqref{eq:rec} fails, every solo stop gives each of the other
players a strictly positive payoff. When $x\ge0$, everyone can wait
forever. Otherwise choose $j$ with
$x_j<0$ and $z\in\Z_j$. Let $j$ draw uniformly from $m$ dates with
$r_{\{j\},t}=z$, while all other players wait forever. Player $j$
best responds. Another player $i$ can improve on $z_i>0$ only by
tying with $j$, an event of probability at most $1/m$ under any pure
deviation. Boundedness gives arbitrarily small regret as $m$ increases.
Assume \eqref{eq:rec} from now on. All vector inequalities are
coordinatewise.

\subsection{Deadlines and best responses}

Let $\mathcal T_u=\{u,u+1,\ldots\}\cup\{\infty\}$ and let
$\mathcal D_u$ be the set of laws supported on a finite subset of
$\{u,u+1,\ldots\}$. Since there are finitely many players, a profile
starting at $u$ has a common deadline exactly when each player's law
belongs to $\mathcal D_u$. Write $u_i(t,P_{-i})$ for player $i$'s
payoff when she chooses $t$ against the independent laws $P_{-i}$.
Define
\begin{align}
 G&=\inf_{P\in\mathcal D_0^I}\operatorname{Reg}(P),\label{eq:G}\\
 \mu_{u,i}&=\inf_{P_{-i}\in\mathcal D_u^{I\setminus\{i\}}}
             \ \sup_{t\in\mathcal T_u}u_i(t,P_{-i}).\label{eq:floor}
\end{align}
In both expressions a deviator may wait beyond the deadline, even
forever. Since at least one opponent is certain to choose a finite
date, neither expression depends on $x$. To prove
Proposition~\ref{prop:det} it remains to show that $G=0$.

Write $\mu_u=(\mu_{u,i})_{i\in I}$. The opponents' laws in
\eqref{eq:floor} may depend on the player $i$ whose best payoff
they minimize. For all starting dates $u$,
\begin{equation}\label{eq:solo}
  \mu_{u,i}\le\max\{0,r_{\{j\},t}^i\}
         \qquad(i\ne j,\ \text{all }t).
\end{equation}
Indeed, choose $m$ occurrences of the table at $t$ after $u$. Let
$j$ draw uniformly from these dates and let the remaining opponents
of $i$ stop after the last of them. If $i$ stops before $j$ she
receives at most zero, and if she stops later she receives
$r_{\{j\},t}^i$. Any pure date ties with $j$ with probability at
most $1/m$. Let $m$ tend to infinity.

\subsection{Payoffs on a finite interval}

A block $P$ on $[u,v)$ consists of independent laws on
$\{u,\ldots,v-1\}\cup\{\pass\}$. A player who passes waits throughout
the interval. Let $\tau_i$ be the probability that player $i$ passes
and put
\[
 s(P)=\prod_i\tau_i,\qquad a(P)=1-s(P),\qquad
 \beta_i(P)=\prod_{j\ne i}\tau_j .
\]
Thus $s(P)$ is the probability of survival through the interval,
$a(P)$ the probability of absorption, and $\beta_i(P)$ the probability
of survival if $i$ passes for sure.

If everyone passes, the payoff is $w\in\R^n$. Write $H_P(w)$ for
the prescribed payoff vector and $B_P(w)_i$ for the highest payoff
player $i$ can obtain by choosing a date in the interval or passing.
For a nonempty interval,
\begin{equation}\label{eq:affine}
  H_P(w)=h_P+s(P)w,\qquad
  B_P(w)_i=\max\{k_i(P),\,b_i(P)+\beta_i(P)w_i\}.
\end{equation}
Here $h_P$ is the unconditional contribution from absorption,
$k_i(P)$ is the best payoff from a date in the interval, and
$b_i(P)$ is the unconditional contribution from opponents' stops
when $i$ passes. All three are independent of $w$. On the empty
interval $H_P$ and $B_P$ are the identity and $s(P)=1$.
Both maps are monotone and $1$-Lipschitz in the sup norm. Hence
the regret
\[
                 \rho_w(P)=\norm{B_P(w)-H_P(w)}
\]
is $2$-Lipschitz in $w$, uniformly over all blocks. It vanishes
exactly when $P$ is a Nash equilibrium at $w$.

Let $QP$ denote the block obtained by playing $Q$ followed by $P$
on consecutive intervals, with independent draws in the two blocks.
If player $i$ passes in $Q$, she faces the original laws of $P$
upon survival. Her best continuation payoff is therefore $B_P(w)_i$.
By \eqref{eq:affine}, only this coordinate of $B_P(w)$ enters
her calculation in $Q$. Thus
\[
 H_{QP}=H_Q\circ H_P,\qquad B_{QP}=B_Q\circ B_P,\qquad
 s(QP)=s(Q)s(P).
\]
The triangle inequality and the Lipschitz bound for $B_Q$ give
\begin{equation}\label{eq:concat}
  \rho_w(QP)\le \rho_{H_P(w)}(Q)+\rho_w(P).
\end{equation}
For every block $P$ on $[u,v)$,
\begin{equation}\label{eq:mu}
                       B_P(\mu_v)\ge\mu_u.
\end{equation}
Indeed, fix $i$ and $\xi>0$. From $v$ onwards append opponents'
laws with a common deadline that hold player $i$'s best payoff to
at most $\mu_{v,i}+\xi$. The combined opponents have a common
deadline starting at $u$, so $i$'s best payoff is at least
$\mu_{u,i}$ by \eqref{eq:floor}. It is at most $B_P(\mu_v)_i+\xi$
by \eqref{eq:affine}. Let $\xi\downarrow0$.

\subsection{Extending a finite prefix}\label{sec:function}

Suppose that $G>0$. Choose $M\ge1$ bounding the entries of all
the remaining tables in absolute value. Then $\mu_u\in[-M,M]^n$
for every $u$. Put
\[
 D=4(M+1),\qquad L=8/G,\qquad
 \sigma=(G/(4D))^2,\qquad 0<\gamma<\min\{1,G/8\}.
\]
Thus $D$ bounds the diameter of $[-M-2,M+2]^n$ in the sup norm.
Write $\one$ for the vector of ones.

For each date $u$ and continuation payoff $w$, define
\begin{equation}\label{eq:Ft}
 F_u(w)=\min_{Q\ \text{on}\ [0,u)}\{L\rho_w(Q)-a(Q)\}.
\end{equation}
The minimum exists by compactness. A Nash equilibrium of the finite
game on $[0,u)$ gives a nonpositive value, so $-1\le F_u(w)\le0$.
For $u=0$ we have $F_0=0$. Each $F_u$ is $2L$-Lipschitz.

Let $P$ be an equilibrium on $[u,v)$ with continuation $w$.
If we append $P$ to a prefix $Q$ with continuation $H_P(w)$,
regret does not increase and absorption increases by $s(Q)a(P)$.
To compare $F_u(H_P(w))$ with $F_v(w)$ we therefore need a lower
bound on the survival probability of a minimizing prefix. We allow
some regret in $P$ as well, since we will vary $w$ while keeping
$P$ fixed.

\begin{lemma}\label{lem:prefix}
For $P$ on $[u,v)$ put $z=H_P(w)$. If $\norm{z}\le M+2$ and
$z\ge\mu_u-\gamma\one$, then
\begin{equation}\label{eq:prefix}
      F_u(H_P(w))-F_v(w)\ \ge\ \sigma a(P)-L\rho_w(P).
\end{equation}
\end{lemma}

\begin{proof}
First we show that every prefix $Q$ on $[0,u)$ satisfies
\begin{equation}\label{eq:tail}
      G\le\rho_z(Q)+\gamma+2D\sqrt{s(Q)}.
\end{equation}
Replacing $z$ by play from date $u$ onwards affects the prescribed
payoff only with probability $s(Q)$. A player who passes for sure
can reach the continuation with higher probability. Choose $h$ with
$\beta_h(Q)$ maximal. For $i\ne h$, independence gives
\[
  \beta_i(Q)^2\le\beta_i(Q)\beta_h(Q)
       =s(Q)\prod_{j\notin\{i,h\}}\tau_j\le s(Q).
\]
Thus only player $h$ can raise the probability of survival above
$\sqrt{s(Q)}$ by deviating.

Fix $\xi>0$. From date $u$ onwards choose opponents' laws with a
common deadline that hold $h$'s best payoff to at most $\mu_{u,h}+\xi$,
and give $h$ any fixed finite date in this continuation. The resulting
profile has a common deadline. Its prescribed payoff differs from
$H_Q(z)$ by at most $Ds(Q)$. Since $z_h\ge\mu_{u,h}-\gamma$, the
best payoff to $h$ rises by at most $\beta_h(Q)(\gamma+\xi)$.
By \eqref{eq:affine}, the best payoff to every other player $i$
rises by at most $D\beta_i(Q)\le D\sqrt{s(Q)}$. Hence
\[
 G\le \rho_z(Q)+Ds(Q)+\gamma+\xi+D\sqrt{s(Q)}.
\]
Let $\xi\downarrow0$ and use $s(Q)\le\sqrt{s(Q)}$ to get \eqref{eq:tail}.

Now let $Q$ minimize \eqref{eq:Ft} at $z$. Since $F_u(z)\le0$,
we have $\rho_z(Q)\le1/L=G/8$. By \eqref{eq:tail},
\[
  2D\sqrt{s(Q)}\ge G-G/8-\gamma>G/2,\qquad s(Q)\ge\sigma .
\]
Using $QP$ in $F_v(w)$ and applying \eqref{eq:concat} gives
\begin{align*}
 F_v(w)&\le L\rho_w(QP)-a(QP)\\
       &\le L\rho_z(Q)-a(Q)+L\rho_w(P)-s(Q)a(P)\\
       &\le F_u(z)+L\rho_w(P)-\sigma a(P). \qedhere
\end{align*}
\end{proof}

\section{Strict increase for a single function}\label{sec:interval}

In a quitting game one can append the same one-stage game to any
finite prefix. Here the length of the prefix determines which table
comes next. Consequently Lemma~\ref{lem:prefix} compares the values
of two different functions. We seek an interval on which a single
function increases from $w$ to $H_P(w)$ for every equilibrium $P$
with $a(P)>0$.

\subsection{A common set of continuation payoffs}

By Arzel\`a--Ascoli and a diagonal subsequence, there are dates $t_k$
increasing to infinity for which
\[
  \mu_{t_k}\longrightarrow\mu,\qquad
  F_{t_k}\longrightarrow F\quad\text{uniformly on compact sets}.
\]
Thin the sequence so that each $J_k=[t_k,t_{k+1})$ contains every
recurring table. This is possible by recurrence and finiteness.
By \eqref{eq:rec} and \eqref{eq:solo}, $\min_i\mu_i\le0$.
Choose $0<\delta<\gamma/2$ distinct from all $\mu_i$ and put
\[
   \ell=\mu-\delta\one,\qquad
   K=\prod_i[\ell_i,M+1],\qquad
   E=\{w\in K\colon\min_i w_i\le0\}.
\]
The set $E$ is nonempty and no endpoint of any coordinate interval
equals zero. On every $J_k$ each player has a date at which her
payoff from stopping alone is zero. Thus everyone passing is an
equilibrium exactly when $w\ge0$, and a strict equilibrium exactly
when $w_i>0$ for every $i$. The set $E$ consists of the points of
$K$ where at least one player weakly prefers a finite date to passing
when all her opponents pass.

\begin{lemma}\label{lem:inv}
For all sufficiently large $k$, every Nash equilibrium $P$ of the
block game on $J_k$ at any $w\in K$ has $H_P(w)\in K$.
\end{lemma}

\begin{proof}
The upper bound follows by convexity. For the lower bound we show
$B_P(\ell)\ge\ell$ for all profiles on sufficiently late intervals.
Let $e_k$ be the larger of $\norm{\mu_{t_k}-\mu}$ and
$\norm{\mu_{t_{k+1}}-\mu}$. Fix a player $i$ and write
$q=1-\beta_i(P)$ for the probability that at least one opponent
chooses a date in $J_k$. By \eqref{eq:affine} and \eqref{eq:mu},
\begin{equation}\label{eq:bound}
 B_P(\ell)_i\ge \mu_{t_k,i}-\beta_i(P)(\delta+e_k)
             \ge \ell_i+\delta q-2e_k .
\end{equation}
If the lower bound failed for infinitely many $k$, we could fix
a player $i$ and take a subsequence along which
$B_P(\ell)_i<\ell_i$. By \eqref{eq:bound} we would have $q\to0$.

If $\ell_i<0$, choosing a date at which $i$ earns zero when stopping
alone gives her at least $-Dq$, which exceeds $\ell_i$ for small $q$.
If $\ell_i>0$, then
$\mu_i=\ell_i+\delta>0$ and \eqref{eq:solo} implies that every
other player's solo stop pays $i$ at least $\mu_i$. Each opponent
draws a finite date with probability at most $q$. By independence
the probability that at least two do so is at most $\binom{n-1}{2}q^2$.
Passing thus gives at least
\[
   (1-q)\ell_i+q\mu_i-D\binom{n-1}{2}q^2\ \ge\ \ell_i
\]
for small $q$, since $\mu_i-\ell_i=\delta>0$. This proves the
lower bound in both cases. At equilibrium we conclude that
$H_P(w)=B_P(w)\ge B_P(\ell)\ge\ell$.
\end{proof}

\subsection{The boundary of the waiting region}

For equilibria on $J_k$ with $w\in K$, Lemmas~\ref{lem:prefix}
and~\ref{lem:inv} give, for large $k$,
\[
 F(H_P(w))-F(w)\ge \sigma a(P)-
      \sup_K|F_{t_k}-F|-\sup_K|F_{t_{k+1}}-F| .
\]
The last two terms tend to zero uniformly in $w$ and $P$. They
may still exceed $\sigma a(P)$ for equilibria in which the players
almost always pass.

Consider $w\in K$ with $w\ge0$ and $w_i=0$. Against opponents who pass,
player $i$ is indifferent between passing and any date at which
she earns zero by stopping alone. If she chooses such a date with
probability $p$ and passes otherwise, the payoff moves from $w$
to $w+p(z-w)$ for some $z\in\Z_i$. This move may induce an opponent
to stop. We need strict increase along the segment even when the
new profile fails to be an equilibrium.

We smooth the functions by averaging over small upward translations
of $w$. The translations give all players a strict incentive to pass
against opponents who pass. We will preserve the increase at equilibria
and obtain a positive directional derivative along each of the
segments just described.

Choose $0<b<1$ with $3Lb<\sigma/2$. Let $\psi$ be a smooth
probability density compactly supported in $(b/2,b)^n$ and set
\[
  f_u(w)=\int F_u(w+z)\psi(z)\,\mathrm{d}z,\qquad
  f(w)=\int F(w+z)\psi(z)\,\mathrm{d}z .
\]
These functions are smooth and $f_{t_k}\to f$ uniformly on compact
sets. Write $\eta=\sigma/2$. For a block $P$ on $J_k$ put
$a=a(P)$, $s=1-a$, and $y=H_P(w)$. Suppose $w,y\in K$ and
$\rho_{w+d}(P)\le ab$ for every $d$ in the support of $\psi$.
For large $k$ we have $\ell\ge\mu_{t_k}-\gamma\one$, since
$\delta<\gamma/2$. Thus $H_P(w+d)=y+sd$ satisfies the bounds
in Lemma~\ref{lem:prefix}. As $\norm{d-sd}\le ab$,
\begin{align*}
 F_{t_k}(y+d)-F_{t_{k+1}}(w+d)
 &\ge F_{t_k}(y+sd)-F_{t_{k+1}}(w+d)-2Lab\\
 &\ge (\sigma-3Lb)a .
\end{align*}
Averaging over the translations gives
\begin{equation}\label{eq:smooth}
           f_{t_k}(y)-f_{t_{k+1}}(w)\ge\eta a .
\end{equation}

In particular, \eqref{eq:smooth} holds for every equilibrium $P$ at
$w\in K$ for large $k$. Indeed, $y\in K$ by Lemma~\ref{lem:inv}.
Translation by $d$ raises the prescribed payoff to player $i$ by
$sd_i$ and her best payoff by at most $\beta_i(P)d_i$. Her regret
at $w+d$ is therefore at most $(\beta_i(P)-s)d_i\le ab$.

\begin{lemma}\label{lem:wall}
Let $w\in K$, $w\ge0$, $w_i=0$, and $z\in\Z_i$. For all sufficiently
small $p>0$ the point $w_p=w+p(z-w)$ belongs to $E$ and
\begin{equation}\label{eq:wall}
  f(w_p)-f(w)\ge\eta p,\qquad
  \nabla f(w)\cdot(z-w)\ge\eta .
\end{equation}
\end{lemma}

\begin{proof}
The $i$th coordinate stays zero. If $w_j=\ell_j$ then $\ell_j>0$
and $j\ne i$, so $z_j\ge\mu_j>\ell_j$ by \eqref{eq:solo}.
The upper bounds follow by convexity. Thus $w_p\in E$ for small $p$.

In every $J_k$ choose a date realizing $z$ and let $i$ stop there
with probability $p$ and pass otherwise. Everyone else passes.
Fix $d$ in the support of $\psi$. At $w+d$, if $p=0$, passing
beats every finite date by at least $b/2$ for every player.
Raising $i$'s stopping probability from zero to $p$ changes the
payoff to any pure action of any opponent by at most $Dp$.
Hence for $2Dp<b/2$ passing remains optimal for the opponents,
uniformly in $k$. Player $i$ incurs regret exactly $pd_i\le pb$.
At $w$ the prescribed payoff is $w_p$ and $a=p$. Thus
\eqref{eq:smooth} gives
\[
                f_{t_k}(w_p)-f_{t_{k+1}}(w)\ge\eta p .
\]
Let $k\to\infty$ at fixed $p$ to obtain the first inequality in
\eqref{eq:wall}. Divide by $p$ and let $p\downarrow0$ for the second.
\end{proof}

\subsection{Equilibria with small probability of stopping}

For a block $P$ with $a(P)>0$, let $z$ be the expected payoff
conditional on absorption. Then
\[
                  H_P(w)-w=a(P)(z-w).
\]
When $a(P)$ tends to zero, the increase in $f$ per unit of absorption
is therefore determined by its derivative in the direction $z-w$.
For equilibria on $J_k$ with $w\in K$, we show that every limiting
direction is a convex combination of those in Lemma~\ref{lem:wall}.

\begin{lemma}\label{lem:strict}
For all sufficiently large $k$, every $w\in K$ and every Nash
equilibrium $P$ of the game on $J_k$ with continuation $w$ satisfy
\begin{equation}\label{eq:strict}
          f(H_P(w))-f(w)\ \ge\ (\eta/2)a(P).
\end{equation}
\end{lemma}

\begin{proof}
Suppose \eqref{eq:strict} fails for equilibria $P_k$ at $w_k\in K$
along a subsequence. Write $a_k=a(P_k)$ and $y_k=H_{P_k}(w_k)$.
Then $a_k>0$, since otherwise $y_k=w_k$. By \eqref{eq:smooth},
\[
 f(y_k)-f(w_k)\ \ge\ \eta a_k-
 \sup_K|f_{t_k}-f|-\sup_K|f_{t_{k+1}}-f| .
\]
Since the left side is less than $(\eta/2)a_k$, we have $a_k\to0$.
Take a further subsequence such that
\[
    w_k\longrightarrow w,\qquad
    z_k=\E_{P_k}[\text{payoff}\mid\text{some player stops in }J_k]
             \longrightarrow z.
\]
We claim that
\begin{equation}\label{eq:cone}
     w\ge0,\qquad z\in\operatorname{conv}
                    \biggl(\bigcup_{i:w_i=0}\Z_i\biggr).
\end{equation}

Since $a_k<1$ eventually, every player passes with positive probability.
Passing is therefore a best response. Its payoff differs from $w_{k,i}$
by at most $Da_k$, since the probability that any opponent draws a
finite date is at most $a_k$. Likewise the payoff to any pure date $t$
differs from $r_{\{i\},t}^i$ by at most $Da_k$. Comparing with a date
attaining the solo maximum yields $w_{k,i}\ge-2Da_k$. For every date
$t$ in the support of player $i$'s law, indifference also gives
\[
                 |w_{k,i}-r_{\{i\},t}^i|\le 2Da_k .
\]
Since $w_i\ge0$ and the possible values of $r_{\{i\},t}^i$ form a
finite subset of $(-\infty,0]$, eventually every pair $(i,t)$ used
with positive probability satisfies $w_i=0$ and $r_{\{i\},t}\in\Z_i$.

Each player chooses a date in $J_k$ with probability at most $a_k$.
Independence gives
\[
 \Prob_{P_k}\bigl(\text{at least two players choose dates in }J_k
                 \mid \text{absorption}\bigr)
       \le \frac{\binom n2 a_k^2}{a_k}\longrightarrow0 .
\]
If exactly one player chooses a date, the payoff belongs to the
union in \eqref{eq:cone}. The payoffs are bounded and the convex
hull of that union is compact, which proves \eqref{eq:cone}.

Now $y_k=w_k+a_k(z_k-w_k)$. The fundamental theorem of calculus
and Lemma~\ref{lem:wall} give
\[
 \frac{f(y_k)-f(w_k)}{a_k}
 =\int_0^1\nabla f\bigl(w_k+r a_k(z_k-w_k)\bigr)
                 \cdot(z_k-w_k)\,\mathrm dr
 \ \longrightarrow\ \nabla f(w)\cdot(z-w)\ \ge\ \eta .
\]
The last inequality follows by linearity in $z-w$. This contradicts
our choice of $P_k$ and $w_k$.
\end{proof}

\section{Counting equilibria by component}\label{sec:degree}

Fix an interval $J=J_k$ for which Lemmas~\ref{lem:inv}
and~\ref{lem:strict} hold. At a maximizer of $f$ on $K$, every
equilibrium on $J$ must have zero probability of absorption.
Thus everyone passes. To follow the equilibria as we lower the
level of $f$, we adapt the component argument of \cite{quitting}.
We will show that in any component meeting $E$, the equilibria
whose payoffs return to that component have nonpositive total degree.
When the component fills $K$, this contradicts the total degree of one.

\subsection{Superlevel sets}\label{sec:levels}

To lower the level one vertex at a time, we approximate $f$ on $K$
by a continuous function $g$ that is affine on each simplex of a
finite triangulation. We choose distinct vertex values, avoid
vertices with a zero coordinate, and preserve the two inequalities
\begin{align}
  g(H_P(w))-g(w)&\ge(\eta/4)a(P)
      &&\text{for Nash equilibria at }w\in K,\label{eq:pl}\\
  g(w_p)-g(w)&\ge(\eta/4)p
      &&\text{for $w_p$ as in Lemma~\ref{lem:wall} and small $p>0$.}\label{eq:plwall}
\end{align}
The displacements satisfy $\norm{H_P(w)-w}\le Da(P)$ and
$\norm{w_p-w}\le Dp$. Thus by \eqref{eq:strict} and \eqref{eq:wall}
it suffices that $g-f$ have Lipschitz constant less than $\eta/(4D)$.

Divide each coordinate interval into $m$ equal parts. If the
relative position of zero in an interval is rational with reduced
denominator $q$, we must avoid multiples of $q$. Since no endpoint
is zero, each such $q$ is at least two, so any sufficiently large
prime $m$ works. Triangulate each small box by ordering the fractional
coordinates within it. These triangulations agree on shared faces.

Interpolate $f$ from the vertices. Each full-dimensional simplex
has a chain of successive edges parallel to the $n$ distinct
coordinate directions. Each partial derivative of the interpolant
is therefore a difference quotient of $f$ along one of these edges.
By uniform continuity of $\nabla f$ we can make the gradient error
in the $\ell^1$ norm less than $\eta/(8D)$ on every simplex. With
the triangulation fixed, perturb the vertex values to make them
distinct while keeping the error below $\eta/(4D)$. Integration
along segments gives the required Lipschitz bound.

Let $X$ be either $\{w\in K:g(w)>c\}$ or $\{w\in K:g(w)\ge c\}$.
Its components correspond to those of the graph on the vertices
in $X$ joined by the triangulation edges between them. Indeed, for
a point of $X$ in a simplex, set the barycentric weights of the
excluded vertices to zero and renormalize. By affinity the retained
weight is positive and the segment to the resulting point stays in
$X$. This construction agrees on common faces and gives a deformation
retraction onto the subcomplex spanned by the retained vertices.
In particular, $X$ has finitely many components, each both open and
closed relative to $X$.

Call a component \emph{marked} if it meets $E$. As the level falls,
a component may grow inside a simplex before it acquires a new
vertex. Inequality~\eqref{eq:plwall} allows us to decide from the
vertices alone whether it has reached $E$.

\begin{lemma}\label{lem:mark}
A component $C$ of $X$ is marked if and only if it contains a
vertex with a negative coordinate.
\end{lemma}

\begin{proof}
Suppose $C$ is marked. Maximize $g$ on $\overline C\cap E$ and let
$w$ be a maximizer. Since $g(w)$ is at least the value at a point
of $C\cap E$, we have $w\in X$, even for a strict superlevel set.
Relative closedness of $C$ in $X$ gives $w\in C$.

If $\min_i w_i=0$, choose $i$ with $w_i=0$ and $z\in\Z_i$.
By Lemma~\ref{lem:wall} and \eqref{eq:plwall}, a short segment
from $w$ towards $z$ lies in $E$ and every point on it other than
$w$ has strictly higher value. The segment belongs to $X$, hence
to $C$, contradicting maximality. Thus $\min_i w_i<0$. If $w$ lies
in the relative interior of a positive-dimensional simplex, a short
move towards its highest vertex increases $g$ while preserving a
negative coordinate. This gives the same contradiction. Hence $w$
is a vertex. The converse follows from the definition of $E$.
\end{proof}

\subsection{Equilibria returning to a component}\label{sec:local}

Represent a profile on $J$ by the unconditional probabilities
$p_{it}$ with which player $i$ chooses date $t$. The profile space is
\[
  \mathcal P=\prod_{i\in I}
        \{p_i\in\R_+^{J}\colon\textstyle\sum_{t\in J}p_{it}\le1\}.
\]
The remaining mass is assigned to passing. Write $H_p$ for the
payoff map. Let $\Delta_{it}(w,p)$ be the payoff difference to $i$
between choosing $t$ and passing against $p_{-i}$. With $\Pi$ the
Euclidean projection onto $\mathcal P$ and $N=n|J|$, define on $\R^N$
\[
   D_w(q)=q-\Pi\bigl(\Pi q+\Delta(w,\Pi q)\bigr).
\]
Every zero of $D_w$ belongs to $\mathcal P$. By the characterization
of Euclidean projection, for $p\in\mathcal P$ we have
\[
 D_w(p)=0\quad\Longleftrightarrow\quad
 \Delta(w,p)\cdot(r-p)\le0\quad\text{for every }r\in\mathcal P .
\]
The contribution $\Delta_i(w,p)\cdot(r_i-p_i)$ is precisely the
gain to player $i$ from switching to $r_i$, including the change in
her passing probability. Varying one player's law at a time shows
that the zeros of $D_w$ are exactly the Nash equilibria at $w$.

We use normalization, additivity, excision and homotopy invariance
of Brouwer degree \cite[Theorems~3.9 and~3.10]{degree}.
For $U=(-1,2)^N$,
\begin{equation}\label{eq:total}
                         \deg(D_w,U,0)=1.
\end{equation}
Indeed, for $0\le\lambda\le1$ every zero of
$q\mapsto q-\lambda\Pi(\Pi q+\Delta(w,\Pi q))$ belongs to
$\mathcal P\subset U$, and at $\lambda=0$ the map is the identity.

For an isolated compact group of equilibria, compute the degree of
$D_w$ on any open neighborhood of the group whose closure lies in
$U$ and contains no other equilibria. Excision makes the choice
immaterial. The empty group has degree zero.

Let $C$ be a component of a strict or weak superlevel set $X$.
For $w\in C$ consider the equilibria that return to $C$,
\[
          \{p\in\mathcal P:D_w(p)=0,\ H_p(w)\in C\}.
\]

\begin{lemma}\label{lem:local}
This group is isolated and compact, and its degree is independent
of the choice of $w\in C$.
\end{lemma}

\begin{proof}
For any equilibrium $p$ at $w$, Lemma~\ref{lem:inv} and
\eqref{eq:pl} give $H_p(w)\in X$. Since $C$ is open and closed
relative to $X$, the group and its complement in the zero set
are disjoint compact sets.

Choose open neighborhoods of the two sets with disjoint closures
in $U$. For $w'\in C$ sufficiently close to $w$, each group stays
in its respective neighborhood. Indeed, if $w_j\to w$ in $C$ and
$D_{w_j}(p_j)=0$, a subsequence converges to a zero $p$ of $D_w$.
Along it, $H_{p_j}(w_j)\to H_p(w)$ in $X$, so membership in $C$
eventually agrees with that of the limit.

As $w'\to w$, the maps $D_{w'}$ converge uniformly to $D_w$ on
$\overline U$. The straight-line homotopy between them therefore
avoids zero on the boundary of the first neighborhood for all
sufficiently close $w'$. The degree is locally constant, hence
constant on $C$.
\end{proof}

Denote this degree by $\iota_X(C)$.

\subsection{How the degree changes at a merger}

Fix a vertex $v$ and set $c=g(v)$. Put
$X=\{g>c\}$ and $Y=\{g\ge c\}$. Call a component of $X$ incident to
$v$ if it contains a vertex adjacent to $v$. Let $\mathcal I$ be
the set of distinct incident components and $d=|\mathcal I|$.
By the graph description, the component $C_*$ of $Y$ containing $v$
satisfies
\[
          C_*\cap X=\bigcup_{C\in\mathcal I}C .
\]
If $d=0$, then $C_*=\{v\}$.

Every other component $C'$ of $Y$ meets $X$ in a single component
$C$. For $w\in C$, all equilibrium payoffs belong to $X$, so the
equilibria returning to $C'$ are exactly those returning to $C$.
Hence $\iota_Y(C')=\iota_X(C)$. The two components have the same
vertices and thus the same mark by Lemma~\ref{lem:mark}. The same
argument applies between consecutive vertex levels.

\begin{lemma}[Merger formula]\label{lem:merger}
Let $\lambda=1$ if all coordinates of $v$ are positive and $\lambda=0$
otherwise. Then
\begin{equation}\label{eq:merger}
   \iota_Y(C_*)=\sum_{C\in\mathcal I}\iota_X(C)+\lambda(1-d).
\end{equation}
\end{lemma}

\begin{proof}
At the profile $p=0$ everyone passes, so the gain from choosing date
$t$ is $\Delta_{it}(w,0)=r_{\{i\},t}^i-w_i$. If some $v_i<0$, a
date attaining $i$'s solo maximum makes passing suboptimal. Hence
$D_v(0)\ne0$. If all $v_i>0$, all the differences are strictly
negative at $v$. For $w$ near $v$ and $q$ near zero the outer
projection in $D_w$ then gives zero, so $D_w(q)=q$. In this case
$p=0$ has local degree one and payoff $w$. In either case a fixed
ball around zero contains no nonzero equilibrium for $w$ near $v$.

Every nonzero equilibrium at $v$ has payoff in $X$ by \eqref{eq:pl}.
This remains true for all $w\in K$ sufficiently close to $v$.
Otherwise we could take $w_j\to v$ and nonzero equilibria $p_j$
at $w_j$ with $g(H_{p_j}(w_j))\le c$. A subsequence would converge
to an equilibrium at $v$ outside the fixed ball, contradicting
\eqref{eq:pl}.

For each $C\in\mathcal I$, let $b_C$ be the degree at $v$ of the
nonzero equilibria with payoff in $C$. The proof of
Lemma~\ref{lem:local}, applied outside the fixed ball, shows that
this degree persists for $w$ near $v$.
Each incident component contains points arbitrarily close to $v$
along an edge. Evaluate its degree at such a point and the new degree
at $v$. By additivity,
\[
     \iota_X(C)=b_C+\lambda,\qquad
     \iota_Y(C_*)=\sum_{C\in\mathcal I}b_C+\lambda .
\]
The all-pass equilibrium contributes $\lambda$ once after the merger
and $d$ times before it. This gives \eqref{eq:merger}, also for $d=0$.
\end{proof}

\subsection{The degree of a marked component}

\begin{lemma}\label{lem:invariant}
For every strict or weak superlevel set $X$ and every component
$C$ of $X$,
\[
   \begin{cases}
     \iota_X(C)=1 & \text{if } C\text{ is unmarked},\\
     \iota_X(C)\le0 & \text{if } C\text{ is marked}.
   \end{cases}
\]
\end{lemma}

\begin{proof}
Lower the level from above the largest vertex value. The assertion
is initially vacuous. At each vertex only $C_*$ needs to be checked.

If $v$ has a negative coordinate, every incident component contains
points with a negative coordinate along an edge near $v$. Hence each
is marked, as is $C_*$. By \eqref{eq:merger} the new degree is the sum
of their nonpositive degrees, with the empty sum equal to zero.

If $v$ is strictly positive, let $m$ of the $d$ incident components
be marked. By Lemma~\ref{lem:mark}, $C_*$ is marked exactly when $m>0$.
By induction and \eqref{eq:merger},
\[
  \iota_Y(C_*)=\sum_{C\in\mathcal I}\iota_X(C)+1-d
          \le (d-m)+1-d=1-m .
\]
For $m=0$ every summand is one, so equality holds and the new degree
is one. For $m>0$ the new degree is nonpositive.
\end{proof}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:det}]
At the lowest vertex value the weak superlevel set is $K$. Its only
component is marked because $K$ meets $E$. Lemma~\ref{lem:invariant}
therefore gives $\iota_K(K)\le0$. But every equilibrium payoff belongs
to $K$, so $\iota_K(K)$ is the total degree, equal to one by \eqref{eq:total}.
This contradiction proves $G=0$ under \eqref{eq:rec}. Restoring the
prefix and letting the mesh tend to zero proves both assertions of
the proposition.
\end{proof}

\paragraph{Acknowledgment.}
The author used OpenAI's Codex in developing and checking the arguments
for deterministic payoff sequences and arbitrary filtrations and in
drafting and revising the manuscript.


\begin{thebibliography}{9}
\small
\setlength{\itemsep}{.3em}

\bibitem{degree}
P.~Benevieri, M.~Furi, M.~P.~Pera and M.~Spadini.
\href{https://arxiv.org/abs/2304.06463}{An introduction to topological
degree in Euclidean spaces}. arXiv:2304.06463 (2023).

\bibitem{quitting}
D.~Moustakas.
\emph{Approximate Nash equilibria in quitting games}.
Manuscript, 12 December 2026.

\bibitem{ss}
E.~Shmaya and E.~Solan.
\href{https://doi.org/10.1214/009117904000000162}{Two-player nonzero-sum
stopping games in discrete time}.
\emph{Annals of Probability} \textbf{32} (2004), 2733--2764.

\bibitem{sst}
R.~S.~Simon, E.~Solan and G.~Tomkowicz.
\href{https://arxiv.org/abs/2611.07184v1}{Multiplayer stopping games
with a conditionally atomless filtration}. arXiv:2611.07184v1 (2026).

\end{thebibliography}
\end{document}